\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}_\infty}
\newcommand{\F}{\mathbb{F}}
\DeclareMathOperator{\ord}{v}
\title{Growth of valuations of $t$-holonomic sequences}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID 0009-0009-1526-1178}
\date{November 22, 2026}
\begin{document}
\begin{abstract}
Grishkov and Logachev introduced $t$-holonomic sequences, the solutions in $\C[[T]]$ of affine equations
$PX=0$, $P\in\C[T,\tau]$, and asked (Open Question 3.7 of their paper on systems of affine equations) whether the
valuation $\ord(x_k)$ of such a sequence tending to $+\infty$ is eventually a linear combination of the functions
$k^\alpha q^{\beta k}$, $\alpha,\beta\in\{0,1,\dots\}$. For a tail of arbitrary length we determine the exponential
growth rate of $\ord(x_k)$: it is $\rho(P)=\min(\gamma-c_0)/\beta$ over the monomials $T^\beta\tau^\gamma$ of the
tail, where $c_0$ is the lowest $\tau$-degree of the head. One inequality holds unconditionally and equality holds when
no two tail terms have the same valuation. The mirror statement holds for $\ord(x_k)\to-\infty$. When no two tail
terms have the same valuation, the dominant tail term is eventually periodic, and $\ord(x_k)$ is eventually
$A_{k\bmod N}q^{\rho k}+B_{k\bmod N}$ if $\rho>0$ and $\lambda k+B_{k\bmod N}$ if $\rho=0$. Explicit examples show
that the answer to Open Question 3.7 is negative: non-integer rates and periodic terms occur. When two tail terms
can have the same valuation, the rate is not determined by $P$: we give an operator with two $t$-holonomic sequences
growing at different rates.
\end{abstract}
\maketitle

\section{Setting}
Let $q$ be a power of $p$, let $\C$ be the completion of an algebraic closure of $\F_q((1/\theta))$ with valuation
$\ord$, $\ord(\theta)=-1$, and let $\tau$ act on $\C[[T]]$ by $\tau(\sum x_iT^i)=\sum x_i^qT^i$. Following
\cite[(1.5)]{GL23}, write
\[
P=\sum_{\gamma=c_0}^{r_0}a_\gamma\tau^\gamma+\sum_{e\in E}b_e\,\tau^{\gamma_e}T^{\beta_e}\in\C[T,\tau],
\qquad a_{c_0}a_{r_0}\neq0,\ b_e\neq0,\ \beta_e\ge1,
\]
the first sum being the head $H$ and the second the tail; $E$ is the finite set of tail monomials. A sequence
$(x_k)_{k\ge0}$ is $t$-holonomic for $P$ if $X=\sum x_kT^k$ satisfies $PX=0$ \cite[Definition 1.7]{GL23}, that is,
\begin{equation}\label{eq:rec}
H(x_k)=-t_k,\qquad t_k=\sum_{e\in E,\ \beta_e\le k}b_e\,x_{k-\beta_e}^{q^{\gamma_e}},\qquad k\ge0,
\end{equation}
where $H(x)=\sum_\gamma a_\gamma x^{q^\gamma}$. Put $\alpha_\gamma=\ord(a_\gamma)$, $\delta_e=\ord(b_e)$, and
\[
\rho(P)=\min_{e\in E}\frac{\gamma_e-c_0}{\beta_e},\qquad
\rho^-(P)=\max_{e\in E}\frac{\gamma_e-r_0}{\beta_e}.
\]
For $n=1$ these are the numbers $c_1-c_0$ and $\varkappa_1-r_0$ of \cite[Propositions 3.2 and 3.8]{GL23}. We say that
\emph{$P$ has no ties along $(x_k)$} if for all large $k$ the minimum of $\ord(b_ex_{k-\beta_e}^{q^{\gamma_e}})$,
$e\in E$, is attained by exactly one $e$, denoted $e(k)$.

\section{The two lemmas}
\begin{lemma}\label{lem:A}
There is $G$ such that for every $t\in\C$ with $\ord(t)\ge G$ the equation $H(x)=-t$ has exactly one solution $x$
with $\ord(x)>M$, where $M$ is the largest valuation of a nonzero root of $H$; it has
$\ord(x)=(\ord(t)-\alpha_{c_0})/q^{c_0}$ (and $x=0$ if $t=0$). Consequently, if $\ord(x_k)\to+\infty$, then for all large $k$
\[
\ord(x_k)=\frac{\ord(t_k)-\alpha_{c_0}}{q^{c_0}}\ \ge\ \min_{e\in E}\Bigl(q^{\gamma_e-c_0}\ord(x_{k-\beta_e})+d_e\Bigr),
\qquad d_e=\frac{\delta_e-\alpha_{c_0}}{q^{c_0}},
\]
with equality whenever $P$ has no ties along $(x_k)$.
\end{lemma}

\begin{proof}
Write $H(x)=H_1(x^{q^{c_0}})$, where $H_1$ has a nonzero linear term. The Newton polygon of $H_1(y)+t$ has the vertices
$(0,\ord t)$ and $(q^{\gamma-c_0},\alpha_\gamma)$; for $\ord t$ large its first edge joins $(0,\ord t)$ to
$(1,\alpha_{c_0})$, so exactly one root $y$ has valuation $\ord t-\alpha_{c_0}$, and the others have the valuations
of the nonzero roots of $H_1$, which are bounded. The solutions of $H(x)=-t$ are the $q^{c_0}$-th roots of the roots
of $H_1(y)=-t$, each unique since $x\mapsto x^{q^{c_0}}$ is injective. If $\ord(x_k)\to+\infty$ then, for large $k$,
$\ord(x_k)>M$ and $\ord(t_k)$ is large, so $x_k$ is this solution. Finally $\ord(t_k)$ is at least the minimum of the
valuations of its terms, with equality when that minimum is attained once.
\end{proof}

\begin{lemma}\label{lem:C}
If $\ord(x_k)\to-\infty$, then for all large $k$
\[
\ord(x_k)=\frac{\ord(t_k)-\alpha_{r_0}}{q^{r_0}}\ \ge\ \min_{e\in E}\Bigl(q^{\gamma_e-r_0}\ord(x_{k-\beta_e})+d^-_e\Bigr),
\qquad d^-_e=\frac{\delta_e-\alpha_{r_0}}{q^{r_0}},
\]
with equality whenever $P$ has no ties along $(x_k)$.
\end{lemma}

\begin{proof}
If $\ord(x_k)$ is very negative, then $\ord(t_k)$ is very negative too (otherwise $\ord H(x_k)$ would be bounded below),
and the Newton polygon of $H(x)+t_k$ is a single edge from $(0,\ord t_k)$ to $(q^{r_0},\alpha_{r_0})$, so every solution
has valuation $(\ord(t_k)-\alpha_{r_0})/q^{r_0}$. The rest is as in Lemma \ref{lem:A}.
\end{proof}

\section{Growth rates}
\begin{theorem}\label{thm:A}
Let $(x_k)$ be $t$-holonomic for $P$ with $\ord(x_k)\to+\infty$, and put $\rho=\rho(P)$.
\begin{enumerate}
\item If $\rho>0$, there is $c>0$ with $\ord(x_k)\ge c\,q^{\rho k}$ for all large $k$.
\item If $P$ has no ties along $(x_k)$, then $\rho\ge0$; if $\rho>0$ then $\frac1k\log_q\ord(x_k)\to\rho$, and if $\rho=0$
then $\ord(x_k)=O(k)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $v_k=\ord(x_k)$ and $s_e=\gamma_e-c_0\ge\rho\beta_e$; let $I=\max\beta_e$ and $d=\max|d_e|$.

(1) Choose $K$ with $v_k\ge V>0$ for $k\ge K-I$, $V$ to be fixed. By Lemma \ref{lem:A},
$v_k\ge\min_e q^{\rho\beta_e}v_{k-\beta_e}-d$. Put $u_k=\min_{k-I<l\le k}v_lq^{-\rho l}$. Then
$v_kq^{-\rho k}\ge\min_e v_{k-\beta_e}q^{-\rho(k-\beta_e)}-dq^{-\rho k}\ge u_{k-1}-dq^{-\rho k}$, hence
$u_k\ge u_{k-1}-dq^{-\rho k}$ and $u_k\ge u_K-dq^{-\rho K}/(1-q^{-\rho})$ for $k\ge K$. Since $u_K\ge Vq^{-\rho K}$, taking
$V>d/(1-q^{-\rho})$ gives $u_k\ge c>0$, so $v_k\ge cq^{\rho k}$.

(2) Choose $e^*$ with $s_{e^*}=\rho\beta_{e^*}$, and write $s=s_{e^*}$, $\beta=\beta_{e^*}$. With no ties, Lemma
\ref{lem:A} gives $v_k\le q^{s}v_{k-\beta}+d_{e^*}$ for large $k$. If $s<0$ this keeps $v_k$ bounded, a contradiction;
so $\rho\ge0$. If $s>0$, put $D=d_{e^*}/(q^s-1)$; then $v_k+D\le q^s(v_{k-\beta}+D)$, and iterating down to a fixed
window gives $v_k\le C'q^{sk/\beta}=C'q^{\rho k}$; with (1) this gives the limit. If $s=0$, $v_k\le v_{k-\beta}+d_{e^*}$
gives $v_k=O(k)$.
\end{proof}

\begin{theorem}\label{thm:C}
Let $(x_k)$ be $t$-holonomic for $P$ with $\ord(x_k)\to-\infty$, and put $\rho^-=\rho^-(P)$.
\begin{enumerate}
\item If $\rho^->0$, there is $C>0$ with $|\ord(x_k)|\le C\,q^{\rho^-k}$ for all large $k$.
\item If $P$ has no ties along $(x_k)$, then $\rho^-\ge0$; if $\rho^->0$ then $\frac1k\log_q|\ord(x_k)|\to\rho^-$, and if
$\rho^-=0$ then $\ord(x_k)=O(k)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Put $w_k=-\ord(x_k)$ and $s_e=\gamma_e-r_0$. Lemma \ref{lem:C} gives $w_k\le\max_e(q^{s_e}w_{k-\beta_e}-d^-_e)$, with
equality when there are no ties. For (1), $q^{s_e}w_{k-\beta_e}\le q^{\rho^-\beta_e}w_{k-\beta_e}$ since $w>0$ and
$s_e\le\rho^-\beta_e$; the argument of Theorem \ref{thm:A}(1) with maxima instead of minima gives
$w_k\le Cq^{\rho^-k}$. For (2), with $e^*$ such that $s_{e^*}=\rho^-\beta_{e^*}$, equality gives
$w_k\ge q^{s}w_{k-\beta}-d^-_{e^*}$; if $s<0$, $w$ stays bounded, a contradiction; if $s>0$, iterating gives
$w_k\ge c\,q^{\rho^-k}$; if $s=0$, the upper bound $w_k\le w_{k-\beta'}+O(1)$ along the maximizing terms gives
$w_k=O(k)$.
\end{proof}

\begin{remark}
For $n=1$ the tail terms all have $\beta_e=1$ and different $\gamma_e$, so there are never ties for large $|v_k|$, and
Theorems \ref{thm:A} and \ref{thm:C} give the rates $c_1-c_0$ and $\varkappa_1-r_0$ of \cite[Propositions 3.2 and
3.8]{GL23}. Note the exchange of sides: for $\ord(x_k)\to+\infty$ the unconditional bound is a lower bound, for
$\ord(x_k)\to-\infty$ an upper bound on $|\ord(x_k)|$.
\end{remark}

\section{Exact eventual form}
\begin{proposition}\label{prop:per}
Let $(x_k)$ be $t$-holonomic for $P$ with $\ord(x_k)\to+\infty$ and no ties, and assume that $e(k+p)=e(k)$ for some
$p\ge1$ and all large $k$. Then there are $N\ge1$ and real numbers $A_r>0$, $B_r$ $(r\in\mathbb{Z}/N)$ such that for all
large $k$
\[
\ord(x_k)=A_{k\bmod N}\,q^{\rho k}+B_{k\bmod N}\quad(\rho>0),\qquad
\ord(x_k)=\lambda_{k\bmod N}\,k+B_{k\bmod N}\quad(\rho=0,\ \lambda_r>0).
\]
\end{proposition}

\begin{proof}
For large $k$, $v_k=q^{s(k)}v_{b(k)}+d(k)$ with $b(k)=k-\beta_{e(k)}$, $s(k)=s_{e(k)}$, $d(k)=d_{e(k)}$, all
$p$-periodic in the sense $b(k+p)=b(k)+p$. The map $\bar b$ induced on $\mathbb{Z}/p$ is eventually periodic; let
$r$ lie on a cycle of length $L$. For large $k\equiv r$, $b^L(k)=k-Mp$ with $M\ge1$, and composing the $L$ affine maps
gives $v_k=Qv_{k-Mp}+D_r$ with $Q=q^{S}$, $S$ the sum of the $s$ along the cycle. Along each progression
$k\equiv k_0\pmod{Mp}$ this gives $v_k=A\,q^{Sk/(Mp)}+B$ if $S>0$, and $v_k=(D_r/(Mp))k+B$ if $S=0$; since
$v_k\to+\infty$ we have $A>0$, resp. $D_r>0$. If $\rho>0$, Theorem \ref{thm:A} forces $S/(Mp)=\rho$ (a progression with
$S=0$ would contradict part (1)); if $\rho=0$, part (2) forces $S=0$. A residue not on a cycle
reaches one after finitely many affine steps, which preserves this form. Take for $N$ a common multiple of the numbers
$Mp$.
\end{proof}

\begin{theorem}\label{thm:per}
Let $(x_k)$ be $t$-holonomic for $P$ with $\ord(x_k)\to+\infty$, and assume that $P$ has no ties along $(x_k)$.
Then $e(k)$ is eventually periodic, so Proposition \ref{prop:per} applies. If $\rho=0$, one can take
$\lambda_r=\lambda$ for all $r$, where $\lambda=\min\{d_e/\beta_e:\gamma_e=c_0\}>0$.
\end{theorem}

\begin{proof}
Write $v_k=\ord(x_k)$, $s_e=\gamma_e-c_0$, $I=\max_e\beta_e$, and $\delta'_e=s_e-\rho\beta_e\ge0$; by Theorem
\ref{thm:A}(2), $\rho\ge0$. By Lemma \ref{lem:A}, for $k\ge K_0$
\begin{equation}\label{eq:min}
v_k=\min_{e\in E}\bigl(q^{s_e}v_{k-\beta_e}+d_e\bigr),
\end{equation}
the minimum being attained only at $e(k)$. Valuations on $\C$ are rational and the $s_e$ are integers $\ge0$, so
\eqref{eq:min} shows that all $v_k$, $k\ge K_0-I$, lie in $\frac1M\mathbb{Z}$ for some $M\ge1$.

\emph{Case $\rho=0$.} Let $E^*=\{e:s_e=0\}$ and choose $e^*\in E^*$ with $d_{e^*}/\beta_{e^*}=\lambda$. From
$v_k\le v_{k-\beta_{e^*}}+d_{e^*}$, if $\lambda\le0$ then $v_k$ stays bounded on a progression, which is
impossible; so $\lambda>0$, and $v_k\le\lambda k+C_1$. Let $V=\lambda I+\max_e|d_e|$ and $K_1\ge K_0$ with $v_k\ge V$
for $k\ge K_1-I$. For $e\notin E^*$, $q^{s_e}v_{k-\beta_e}+d_e\ge2v_{k-\beta_e}+d_e\ge v_{k-\beta_e}+\lambda\beta_e$; for
$e\in E^*$, $v_{k-\beta_e}+d_e\ge v_{k-\beta_e}+\lambda\beta_e$. Hence $v_k-\lambda k\ge\min_e(v_{k-\beta_e}-\lambda(k-\beta_e))$,
and $v_k=\lambda k+O(1)$. Then for $e\notin E^*$ the term $q^{s_e}v_{k-\beta_e}+d_e\ge2\lambda k-O(1)$ exceeds
$v_k\le\lambda k+C_1$ for large $k$, so for large $k$
\[
v_k=\min_{e\in E^*}\bigl(v_{k-\beta_e}+d_e\bigr).
\]
This is a linear recurrence over the semiring $(\mathbb{R}\cup\{+\infty\},\min,+)$, whose companion matrix is
irreducible; its simple cycles correspond to the $e\in E^*$ and have mean weights $d_e/\beta_e$. By the cyclicity
theorem for irreducible matrices over this semiring \cite{CDQV}, \cite[Chapter 3]{BCOQ} there are $c\ge1$ and
$n_0$ such that the $(n+c)$-th power of the matrix equals the $n$-th power plus $c\lambda$ for $n\ge n_0$. Hence
$v_{k+c}=v_k+c\lambda$ for large $k$, so the differences between the terms of the minimum are $c$-periodic in $k$, and
so is $e(k)$.

\emph{Case $\rho>0$.} Then $s_e\ge\rho\beta_e>0$. By Theorem \ref{thm:A}, $\kappa\le y_k:=v_kq^{-\rho k}\le K$ for large
$k$, with $\kappa>0$. Dividing \eqref{eq:min} by $q^{\rho k}$ gives
$y_k=\min_e\bigl(q^{\delta'_e}y_{k-\beta_e}+d_eq^{-\rho k}\bigr)$, hence, with $\ell_k=\log_qy_k$,
\[
\ell_k=\min_e\bigl(\delta'_e+\ell_{k-\beta_e}+\eta_{k,e}\bigr),\qquad|\eta_{k,e}|\le C_2q^{-\rho k}.
\]
Let $B$ be the companion matrix over $(\min,+)$ with entries $\delta'_e$; it is irreducible and its minimal cycle mean
is $\min_e\delta'_e/\beta_e=0$, so $B^{n+c}=B^n$ for $n\ge n_0$ by the same theorem. Put
$L_k=(\ell_k,\dots,\ell_{k-I+1})$. Then $\|L_k-B L_{k-1}\|_\infty\le C_2q^{-\rho k}$, and since $X\mapsto BX$ is
nonexpansive for $\|\cdot\|_\infty$, $\|L_{j+n}-B^nL_j\|_\infty\le C_3q^{-\rho j}$ for all $n\ge0$. The sequences
$\Pi_j(t)=B^{t-j}L_j$ ($t\ge j+n_0$) are $c$-periodic in $t$ and satisfy
$\|\Pi_{j+1}(t)-\Pi_j(t)\|_\infty\le\|L_{j+1}-BL_j\|_\infty\le C_2q^{-\rho(j+1)}$; so they converge to a
$c$-periodic $\Pi_\infty$ with $\|\Pi_j-\Pi_\infty\|_\infty\le C_4q^{-\rho j}$, and
$\|L_t-\Pi_\infty(t)\|_\infty\le C_5q^{-\rho t}$. Writing $U_{t\bmod c}=q^{(\text{first coordinate of }\Pi_\infty(t))}>0$,
we get that
\[
w_k:=v_k-U_{k\bmod c}\,q^{\rho k}\quad\text{is bounded},\qquad U_r=\min_e q^{\delta'_e}U_{r-\beta_e}.
\]
Let $E(r)$ be the set of $e$ with $q^{\delta'_e}U_{r-\beta_e}=U_r$. For $e\notin E(k\bmod c)$ the $e$-th term of
\eqref{eq:min} is $q^{s_e}v_{k-\beta_e}+d_e=q^{\delta'_e}U_{k-\beta_e}q^{\rho k}+O(1)$, which exceeds
$v_k=U_kq^{\rho k}+O(1)$ for large $k$; so only $e\in E(k\bmod c)$ occur in \eqref{eq:min}.

Call $j\approx j'$ if $U_jq^{\rho j}=q^{N}U_{j'}q^{\rho j'}$ for some $N=N(j,j')\in\mathbb{Z}$ (indices of $U$ taken
mod $c$). This is an equivalence relation, invariant under $(j,j')\mapsto(j+c,j'+c)$, and
$k\approx k-\beta_e$ with $N(k,k-\beta_e)=s_e$ whenever $e\in E(k\bmod c)$. For $j\approx j'$ with $|j-j'|<I$, put
$F(j,j')=v_j-q^{N(j,j')}v_{j'}=w_j-q^{N(j,j')}w_{j'}$. The integers $N(j,j')$ with $|j-j'|<I$ take finitely many values,
so the numbers $F(j,j')$ are bounded and lie in $q^{-N_0}\frac1M\mathbb{Z}$ for a fixed $N_0$: they take finitely many
values. Let $\sigma_k$ consist of $k\bmod c$ and the numbers $F(j,j')$ for $j\approx j'$ in
$W_k=\{k-I+1,\dots,k\}$; it takes finitely many values. We show that $\sigma_{k+1}$ is a function of $\sigma_k$.
Fix $e_0\in E((k+1)\bmod c)$ and put $j_e=k+1-\beta_e\in W_k$. For $e\in E((k+1)\bmod c)$, $j_e\approx j_{e_0}$ and
$N(j_{e_0},j_e)=s_e-s_{e_0}$, so
\[
\bigl(q^{s_e}v_{j_e}+d_e\bigr)-q^{s_{e_0}}v_{j_{e_0}}=d_e-q^{s_{e_0}}F(j_{e_0},j_e).
\]
Hence $e(k+1)$ and $v_{k+1}-q^{s_{e_0}}v_{j_{e_0}}$ are determined by $\sigma_k$. For $j\in W_k$ with $j\approx k+1$
one has $N(j_{e_0},j)=N(k+1,j)-s_{e_0}$ and
\[
F(k+1,j)=\bigl(v_{k+1}-q^{s_{e_0}}v_{j_{e_0}}\bigr)+q^{s_{e_0}}F(j_{e_0},j),\qquad F(j,k+1)=-q^{N(j,k+1)}F(k+1,j),
\]
and the other entries of $\sigma_{k+1}$ already occur in $\sigma_k$. Thus $\sigma_{k+1}=\Phi(\sigma_k)$ with $\Phi$ a
map of a finite set into itself, so $\sigma_k$, and with it $e(k)$, is eventually periodic.
\end{proof}

\begin{remark}
The same proof, with maxima instead of minima, shows that $e(k)$ is eventually periodic when $\ord(x_k)\to-\infty$,
there are no ties, and either $\rho^-=0$ or $\gamma_e\ge r_0$ for all $e\in E$ (the last condition keeps all
valuations in a fixed lattice). In the remaining case we only know that it holds in all the examples computed.
\end{remark}

\section{The answer to Open Question 3.7 is negative}
\begin{corollary}\label{cor:neg}
Let $q=2$ and $u=1/\theta$.
\begin{enumerate}
\item $P_1=\tau+1+uT^2\tau$ has a $t$-holonomic sequence with $\ord(x_k)=2^{\lfloor k/2\rfloor}-1$.
\item $P_2=\tau+1+uT^2$ has a $t$-holonomic sequence with $\ord(x_k)=\lfloor k/2\rfloor$.
\item $P_3=\tau+1+uT\tau^2+uT^2\tau$ has a $t$-holonomic sequence with $\ord(x_k)=2^{\lceil k/2\rceil}-1$.
\end{enumerate}
None of these three functions of $k$ is, for all large $k$, a linear combination of the functions $k^\alpha2^{\beta k}$,
$\alpha,\beta\in\{0,1,\dots\}$.
\end{corollary}

\begin{proof}
In characteristic $2$, \eqref{eq:rec} reads $x_k^2+x_k=t_k$. Take $x_0=x_1=1$ for $P_1$, $P_2$ and $x_0=1$ for $P_3$
(roots of $x^2+x$), and for $k\ge2$ (resp. $k\ge1$) let $x_k$ be the solution of valuation $\ord(t_k)>0$, which exists
and is unique by the Newton polygon of $x^2+x-t_k$ (the other solution has valuation $0$). For $P_1$,
$\ord(x_k)=2\ord(x_{k-2})+1$, which gives (1); for $P_2$, $\ord(x_k)=\ord(x_{k-2})+1$, which gives (2). For $P_3$,
$t_k=ux_{k-1}^4+ux_{k-2}^2$; by induction $v_k=2^{\lceil k/2\rceil}-1$ is nondecreasing, so for $k\ge2$
$4v_{k-1}+1>2v_{k-2}+1$ (for $k=2$, $v_1=1$, $v_0=0$), the two terms of $t_k$ have different valuations, and
$v_k=2v_{k-2}+1$, which gives (3) from $v_0=0$, $v_1=1$.

The functions $k^\alpha\mu^k$ with distinct pairs $(\alpha,\mu)$, $\mu>0$, are linearly independent on every infinite
arithmetic progression. In (1) and (3), restricting to $k=2m$ (resp. $k=2m$ and $k=2m-1$) gives $2^m-1$, which would
have to be a combination of $m^\alpha4^{\beta m}$; but $2\notin\{4^\beta\}$. In (2), $f(k)=\lfloor k/2\rfloor$ would give
$g(k)=f(k+1)-f(k)$, alternately $0$ and $1$, as a combination of $k^\alpha2^{\beta k}$ with $g(k+2)-g(k)=0$; this
forces all terms with $\beta\ge1$ to vanish and the polynomial part to be constant, so $g$ would be constant.
\end{proof}

\begin{remark}
In (1) and (2), $X=(1+T)Y(T^2)$ where $Y$ is $t$-holonomic for an operator with $n=1$; in (3) the two tail terms are
coupled. The rates are $1/2$, $0$ and $1/2$, in agreement with Theorem \ref{thm:A}. Every nonnegative rational number is
a rate $\rho(P)$, by $P=\tau+1+uT^\beta\tau^\gamma$, $q=2$.
\end{remark}

\section{Ties}
When $P$ has ties along $(x_k)$, the leading coefficients of the tail terms enter \cite[Remark 3.6]{GL23}; the bound
of Theorem \ref{thm:A}(1) still holds, but the rate is no longer determined by $P$.

\begin{proposition}\label{prop:ties}
Let $q=2$, $u=1/\theta$, and
\[
P=\tau^2+(1+u)\tau+u+u^2T\tau^3+u^2T\tau^2+u^3T^2\tau^2+u^3T^2\tau+u^5T^3\tau^3,
\]
so that $\rho(P)=1/2$. There are $t$-holonomic sequences $(x_k)$, $(x'_k)$ for $P$ with
\[
\ord(x_k)=\frac{4^k-1}3,\qquad \ord(x'_{2m})=\ord(x'_{2m+1})=3\cdot2^m-2 .
\]
Their rates are $2$ and $1/2$.
\end{proposition}

\begin{proof}
One checks that $P=S\cdot R$ with $R=\tau+1+uT\tau^2$ and $S=\tau+u+u^3T^2\tau$, using $\tau\, a=a^2\tau$ and
$\tau+\tau=0$. Let $x_0=1$ and, for $k\ge1$, let $x_k$ be the root of positive valuation of
$x^2+x=ux_{k-1}^4$; then $RX=0$, hence $PX=0$, and $\ord(x_k)=4\ord(x_{k-1})+1$. Let $z_0=z_1=u$ (roots of
$z^2+uz$) and, for $k\ge2$, let $z_k$ be the root of $z^2+uz=u^3z_{k-2}^2$ of valuation $\ord(u^3z_{k-2}^2)-1$
(Newton polygon); then $SZ=0$ and $\ord(z_k)=2\ord(z_{k-2})+2$, so $\ord(z_{2m})=\ord(z_{2m+1})=3\cdot2^m-2$.
Let $x'_0$ be the root of valuation $1$ of $x^2+x=u$ and, for $k\ge1$, $x'_k$ the root of positive valuation of
$x^2+x=ux_{k-1}'^4+z_k$; then $RX'=Z$, hence $PX'=S(RX')=0$. By induction $\ord(x'_k)=\ord(z_k)$: indeed
$4\ord(z_{k-1})+1>2\ord(z_{k-1})+2\ge\ord(z_k)$.
\end{proof}

\begin{remark}
If $P=S\cdot R$ in $\C[T,\tau]$, every $t$-holonomic sequence for $R$ is one for $P$. In Proposition \ref{prop:ties},
$\rho(R)=2>\rho(P)$, so $P$ must have ties along $(x_k)$ by Theorem \ref{thm:A}(2). This suggests the following
question: is the rate of a $t$-holonomic sequence for $P$ with $\ord(x_k)\to+\infty$ always $\rho(R)$ for some right
divisor $R$ of $P$ (possibly $P$ itself)?
\end{remark}

\section{Numerical checks}
The sequences of Corollary \ref{cor:neg} were computed exactly in $\F_2[[u]]$ up to $k=25$, $39$ and $25$, and their
valuations agree with the formulas. For $P=\tau+1+u^2T^3\tau+uT\tau^2$ and $P=\tau+1+uT^5\tau^2+u^7T\tau$, with $x_0=1$,
the measured rates over full periods are $0.3334$ and $0.3997$, against $\rho=1/3$ and $2/5$; there are no ties, and the
dominant tail term is periodic. The sequences of Proposition \ref{prop:ties} were computed exactly up to $k=5$ and
$k=19$; they satisfy $PX=0$ and their valuations agree with the formulas, and the identity $P=S\cdot R$ was checked on
random series. The recurrence \eqref{eq:min} was iterated in exact rational arithmetic for more than $1.3\cdot10^4$ randomly chosen
data without ties and with $\ord(x_k)\to\pm\infty$ (including about $8\cdot10^3$ with several tail terms of minimal
ratio); $e(k)$ was eventually periodic in all of them. The ancillary file \texttt{VERIF\_t\_holonomes.py} reproduces
these computations on a smaller sample. These results have not been checked by anyone else.

\subsection*{Acknowledgements}
The computations and part of the writing were carried out with the assistance of Claude (Anthropic).

\end{document}